\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An Upper Bound for the Pyjama Problem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\R/\Z}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{An Upper Bound for the Pyjama Problem}
\author{Samuel Korsky}
\date{December 13, 2026}

\begin{document}

{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent Let $N(\eps)$ be the least number of rotations of the periodic stripe $\{(x,y):\operatorname{dist}(x,\Z)\le\eps\}$ that cover the plane. We prove that $N(\eps)\le (1/\eps)\cdot(\log(1/\eps))^c$ for some absolute constant $c$ and all sufficiently small $\eps$. 
\end{abstract}

\section{Introduction}

Write $\|x\|=\operatorname{dist}(x,\Z)$ and identify the plane with $\C$. The pyjama stripe
\[
E(\eps)=\{z\in\C:\|\re z\|\le\eps\}
\]
consists of vertical strips of width $2\eps$ centred on the lines with integer first coordinate. A unit complex number $u$ gives a rotation of this stripe, namely the set of $z$ for which $\|\re(uz)\|\le\eps$. We say that $u$ hits $z$ if this inequality holds. For $0<\eps<1/2$, let $N(\eps)$ be the least number of rotations needed to hit every point of the plane.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that, for all sufficiently small $\eps$,
\[
N(\eps)\le \frac{1}{\eps}\cdot\left(\log\frac{1}{\eps}\right)^c.
\]
\end{theorem}

Iosevich, Kolountzakis and Matolcsi~\cite{ikm} posed the problem of deciding whether $N(\eps)$ is finite for every $\eps>0$. Manners~\cite{manners} proved that it is, using a dynamical argument inspired by Furstenberg's $\times 2,\times 3$ theorem. Kravitz and Leng~\cite{kl} obtained the first quantitative bound, showing that $\exp(\exp(\exp(\eps^{-O(1)})))$ rotations suffice. Li~\cite{li} reduced this to $\exp((\log(1/\eps))^{50000})$.

Each rotation occupies a fraction $2\eps$ of a large disk in the limit, so $N(\eps)\ge 1/(2\eps)$. Korsky~\cite{korsky} proved that $\eps N(\eps)\to\infty$ as $\eps\to0$. Thus the factor multiplying $1/\eps$ must grow. Theorem~\ref{thm:main} bounds it by a power of a logarithm. In particular,
\[
\lim_{\eps\to0}\frac{\log N(\eps)}{\log(1/\eps)}=1.
\]

Consider first the problem of covering a disk of radius $R$. A uniform random rotation hits any fixed point with probability at least a constant times $\eps$, uniformly in its distance from the origin. We prove a slightly more general estimate that will also be useful for the whole plane.

\begin{lemma}\label{lem:diff}
Let $X,X'$ be independent random variables with the same distribution on $\T$. Let $t$ be uniform on $[0,2\pi]$ and independent of them. For $r\ge0$ and $0<\delta<1/2$,
\[
\mathbb P\big(\|X-X'+r\cos t\|\le\delta\big)\ge\frac{1}{\pi\lceil1/\delta\rceil}.
\]
\end{lemma}

\begin{proof}
For $r=0$, partition the circle into $h=\lceil1/\delta\rceil$ equal arcs with probabilities $p_1,\ldots,p_h$. The probability that $X,X'$ fall in the same arc is $\sum_j p_j^2\ge1/h$ by Cauchy--Schwarz.

For $r>0$, the density of $r\cos t$ on $(-r,r)$ is $1/(\pi\sqrt{r^2-x^2})\ge1/(\pi r)$. If $U,U'$ are independent uniform points of $[0,r]$, the density of $U-U'$ is at most $1/r$ and vanishes outside $[-r,r]$. Thus the probability in the lemma is at least $1/\pi$ times the corresponding probability with $U-U'$ in place of $r\cos t$, taking $U,U'$ independent of $X,X'$. Apply the first case to $X+U$ and $X'+U'$ modulo one.
\end{proof}

Taking $X=X'=0$ and $r=|z|$ gives the assertion about a uniform rotation. For $R\ge1$, partition the disk into $O((R/\eps)^2)$ cells of diameter at most $\eps/2$ and choose a point in each cell. If a random rotation hits each chosen point at half-width $\eps/2$ with probability at least $\delta$, the probability that $s$ independent rotations miss a given point is at most $e^{-\delta s}$. A union bound gives a cover of the disk at half-width $\eps$ with $O(\delta^{-1}\cdot\log(R/\eps))$ rotations. For uniform rotations this is $O(\eps^{-1}\cdot\log(R/\eps))$.

To cover the plane we need a way to keep the number of tests finite. One possibility is to take finitely many rational rotations, meaning unit complex numbers in $\Q(i)$. Their stripes have a common period in each coordinate. They also miss a common point. Write each rotation as $(a+bi)/d$ in lowest terms. Since $a^2+b^2=d^2$, the denominator $d$ is odd and exactly one of $a,b$ is odd. Take an odd common multiple $D$ of the denominators. Every one of these rotations sends $D(1+i)/2$ to a point whose real part is a half-integer.

As in the work of Manners~\cite{manners}, Kravitz and Leng~\cite{kl} and Li~\cite{li}, we first describe the points missed by rational rotations. Our description allows us to prescribe a large integer $M$ and force each missed point to be close to a Gaussian rational $(M/b)\cdot a$, with a bound on $b$ independent of $M$. This lets us clear the denominators of a second family of rotations chosen in a larger field. In the resulting probability estimate we will compare the contribution of the rational approximations to the difference $X-X'$ in Lemma~\ref{lem:diff}. The errors in the approximations give rise to the term $r\cos t$.

\section{Two covering lemmas}

Put $L=\log(1/\eps)$. We call a quantity \emph{polynomially bounded} if it is at most $L^{O(1)}$. The union bound above costs a factor of order $\log(2J)$ for $J$ tests, so we can afford as many as $\exp(L^{O(1)})$ tests. The estimates in each lemma are uniform once the powers in its hypotheses are fixed.

\begin{lemma}\label{lem:approx}
There is an integer $H\ge2$ with $\log H$ polynomially bounded such that the following holds. Given a positive integer $M$ with $\log M$ polynomially bounded and any $x\in\C$ with $|x|\le2$, one can choose $(1/\eps)\cdot L^{O(1)}$ rotations so that every missed point $z$ satisfies
\[
|xz-q|\le H,\qquad q=\frac{M}{b}\cdot a,\qquad a\in\Z[i],\quad b\in\Z,\quad 1\le b\le H.
\]
\end{lemma}

The freedom to choose $x$ lets us obtain approximations to several multiples of the same point. In addition to $1$ we use sums of two conjugate roots of unity. For a prime $\ell\equiv-1\pmod{12}$ put
\[
d=\frac{\ell-1}{2},\qquad \zeta=e^{2\pi i/\ell},\qquad x_0=1,\qquad x_k=\zeta^k+\zeta^{-k}\quad(1\le k<d).
\]

\begin{lemma}\label{lem:cover}
Suppose $\ell$ and $\log H$ are polynomially bounded. One can choose a positive integer $M_\ell$ with $\log M_\ell$ polynomially bounded and $(1/\eps)\cdot L^{O(1)}$ rotations that hit every $z$ satisfying
\[
|x_kz-q_k|\le H,\qquad q_k=\frac{M_\ell}{b_k}\cdot a_k,\qquad a_k\in\Z[i],\quad b_k\in\Z,\quad 1\le b_k\le H
\]
for $0\le k<d$, provided no prime divisor of $b_0$ is congruent to $1$ or $-1$ modulo $\ell$.
\end{lemma}

The congruence condition concerns only the denominator belonging to $x_0=1$. We can therefore meet it by using the same approximation to $z$ for many choices of $\ell$.

\begin{proof}[Proof of Theorem~\ref{thm:main} from the two lemmas]
Take $H$ from Lemma~\ref{lem:approx} and use the first $\lceil 3\log_2(2H)\rceil$ primes $\ell\equiv-1\pmod{12}$. Their number and their sizes are polynomially bounded by the prime number theorem in this fixed progression. Include the rotations of Lemma~\ref{lem:cover} for each $\ell$.

Apply Lemma~\ref{lem:approx} once with $x=1$ and $M=\prod_\ell M_\ell$. For each $\ell$, apply it also with $M=M_\ell$ and $x=x_k$ for $1\le k<d$. Include all these rotations. Since $\log M=\sum_\ell\log M_\ell$ is polynomially bounded and we have made only polynomially many applications, the total number of rotations is $(1/\eps)\cdot L^{O(1)}$.

Suppose $z$ is missed. The application with $x=1$ gives one denominator $b_0\le H$ that works for every $\ell$, since $M_\ell\mid M$. Each $\ell$ excluded by a prime divisor of $b_0$ divides the integer
\[
\prod_{p\mid b_0}(p^2-1)\le b_0^2\le H^2,
\]
where the product is over primes. This integer has at most $2\log_2 H$ distinct prime divisors. For any remaining $\ell$ all the hypotheses of Lemma~\ref{lem:cover} hold, so one of its rotations hits $z$.
\end{proof}

\section{Rational rotations}\label{sec:rational}

We prove Lemma~\ref{lem:approx} in two steps. We first arrange for the approximations to have a large common Gaussian factor in their numerators. This factor can be chosen after the bounds on the errors and the denominators are fixed. It will force the approximation to $xz$ to equal $M$ times the approximation to $(x/M)\cdot z$.

\begin{lemma}\label{lem:spacing}
There is an integer $H_0\ge2$ with $\log H_0$ polynomially bounded such that, given $R\ge2$ with $\log R$ polynomially bounded, one can find $\gamma\in\Z[i]$ with $|\gamma|>R$ and $(1/\eps)\cdot L^{O(1)}$ rational rotations so that each missed point $z$ admits a $q\in\Q(i)$ with
\[
|z-q|\le H_0,\qquad bq\in\gamma\Z[i]\quad\text{for some integer }1\le b\le H_0.
\]
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:approx} from Lemma~\ref{lem:spacing}]
Set $H=H_0^2$ and apply Lemma~\ref{lem:spacing} with $R=4MH_0^5$. Every complex number of modulus at most two is the sum of two unit complex numbers. Write $x=u+v$ and $x/M=u'+v'$ in this way. Multiply the rotations of the lemma in turn by $u,v,u',v'$ and take the union.

If $z$ is missed, adding the approximations in pairs gives $q,q'$ with
\[
|xz-q|\le2H_0,\qquad |(x/M)\cdot z-q'|\le2H_0.
\]
Multiplying $q-Mq'$ by the product of the four denominators gives an element of $\gamma\Z[i]$ of modulus at most $H_0^4(2H_0+2MH_0)\le R$. It must vanish. Thus $q=Mq'$, and the product of the two denominators used for $q'$ is at most $H_0^2$.
\end{proof}

To prove Lemma~\ref{lem:spacing} we will pair up rotated copies of $z$. When the difference of a pair is close to a suitably divisible Gaussian integer, we can divide by the difference of the rotations and obtain the required approximation. In the other case we will show that a random rotation hits at least one end of the pair with useful probability.

Choose a prime $P\equiv1\pmod4$ between $\eps^{-32}$ and $2\eps^{-32}$ by the prime number theorem in arithmetic progressions. Write $P=\varpi\bar\varpi$ in $\Z[i]$ and put $\theta=\bar\varpi/\varpi$. Multiplication by $\theta$ removes one factor of $\varpi$ from a Gaussian integer divisible by $\varpi$. We use the identification
\[
\Z/P^a\Z\simeq\Z[i]/\varpi^a\Z[i]\qquad (a\ge1)
\]
induced by the inclusion of the integers. Indeed, an ordinary integer divisible by $\varpi^a$ is also divisible by $\bar\varpi^a$, and the two rings have the same size.

\emph{Representing the units by rotations.} For each $a\ge1$ we can choose rational rotations representing every unit modulo $\varpi^a$ exactly once, with a common positive integer denominator prime to $P$ whose logarithm is $O((a\log P)^2)$. To see this, take a generator $u$ of the cyclic unit group of order $m=P^{a-1}(P-1)$. For $0\le j<\lceil\log_2 m\rceil$ choose $c_j\in\Z[i]$ satisfying
\[
c_j\equiv u^{2^j}\pmod{\varpi^a},\qquad c_j\equiv1\pmod{\bar\varpi^a},\qquad |c_j|\le2P^a.
\]
The Chinese remainder theorem gives the first two conditions, and we may reduce both coordinates modulo $P^a$. Then $c_j/\bar c_j$ represents $u^{2^j}$. Use the binary expansion of each exponent from $0$ to $m-1$ to form the corresponding product of rotations. The common denominator $\prod_j|c_j|^2$ has the asserted properties.

Let $\nu$ be uniform on these representatives for $a=1$, with common denominator $B$. Put
\[
n=\left\lceil\frac{20(\log B+L)}{\log P}\right\rceil
\]
and let $\mu$ be independent and uniform on the representatives for $a=n$, with common denominator $D$. Thus $\log B=O(L^2)$, $n=O(L)$ and $\log D=O(L^4)$. The role of $\mu$ is to spread a difference over many residues. The role of $\nu$ is to turn a single digit of one endpoint into a hit.

\begin{lemma}\label{lem:pair}
Suppose $x-y=A+w$, where $0\ne A\in BD\Z[i]$ and $|w|\le1$. Let $t$ be the largest integer such that $\varpi^t\mid A$. Choose $X$ uniformly from the two endpoints $x,y$ and $s$ uniformly from $\{1,\ldots,n\}$, independently of one another and of $\mu,\nu$. Then
\[
\mathbb P\left(\left\|\re(\nu\theta^{s+t}\mu X)\right\|\le\eps/4\right)\gg\frac{\eps}{n}.
\]
\end{lemma}

\begin{proof}
Round $\mu\theta^t x,\mu\theta^t y$ to the nearest Gaussian integers $U,V$, breaking ties in a fixed way. Since $P\nmid BD$, the number $\theta^t A$ still belongs to $BD\Z[i]$ and is prime to $\varpi$. Thus $\mu\theta^t A$ is a Gaussian integer uniform modulo $\varpi^n$ among the units. The difference $U-V$ differs from this integer by a Gaussian integer of modulus at most three. It follows that
\[
\mathbb P(U-V\equiv r\!\!\pmod{\varpi^n})\ll P^{-n}
\]
for every residue $r$.

\emph{Finding a digit with small point probabilities.} For each endpoint record the residue of its rounded value modulo $B$ and the cell containing its rounding error in a grid of squares of diameter at most $\eps/16$. There are $O(B^2\eps^{-2})$ possible records. Read the $n$ digits of its rounded value modulo $\varpi^n$, starting with the residue modulo $\varpi$. Each successive digit specifies a lift from one power of $\varpi$ to the next, with $P$ choices.

At each step condition on the record and all preceding digits of that endpoint. Call a digit \emph{heavy} if its conditional probability exceeds $P^{-1/4}$ and \emph{light} otherwise. There are at most $P^{1/4}$ heavy choices at each step. For each fixed record there are consequently at most $P^{n/4}$ possible strings consisting entirely of heavy digits. If all digits at both endpoints are heavy, $U-V$ has at most
\[
O(B^4\eps^{-4}P^{n/2})=o(P^n)
\]
possible residues. By the preceding probability bound this happens with probability $o(1)$. Hence the digit selected by $X$ and $s$ is light with probability at least $1/(3n)$.

\emph{Using the selected digit.} Condition on $X,s$, the record and the first $s-1$ digits at $X$. The rounded value now has the form
\[
U_0+B\varpi^{s-1}j,\qquad j\in\Z[i],
\]
where $U_0$ is fixed by the Chinese remainder theorem. The residue of $j$ modulo $\varpi$ specifies the selected digit bijectively. Write $\rho_j$ for the conditional mass at $j\in\F_P$ if that digit is light, and zero otherwise. Thus $\rho_j\le P^{-1/4}$ and the average of $\alpha=\sum_j\rho_j$ over the conditioning is at least $1/(3n)$.

Replace the rounding error by the centre of its cell, changing the real part after rotation by at most $\eps/16$. The part of the resulting real phase that depends on $j$ is
\[
\re\left(\frac{(B\nu)\bar\varpi^s j}{\varpi}\right)\pmod1.
\]
The map $v\mapsto\re(v/\varpi)\pmod1$ on $\Z[i]/\varpi\Z[i]$ is additive and nonzero, as one sees by taking $v=1$. Since $(B\nu)\bar\varpi^s$ is uniform modulo $\varpi$ on $\F_P^\times$, the phase has the form $aj/P+\beta(a)$ with $a$ uniform on $\F_P^\times$. Here $a$ determines $\nu$ because we used just one representative per unit. In particular the shift $\beta(a)$ may depend on $a$.

We need a bound that works for every shift. Partition the residues $0,\ldots,P-1$ into $\lceil16/\eps\rceil$ consecutive blocks $I$ of sizes differing by at most one. For the moment take $a,b$ independently uniform on all of $\F_P$ and put $W_I=\sum_{aj+b\in I}\rho_j$. For distinct $j,j'$ the residues $aj+b,aj'+b$ are independent and uniform. Thus $W_I$ has mean $\alpha\cdot (|I|/P)$ and variance at most $(|I|/P)\cdot\sum_j\rho_j^2$. Summing gives
\[
\mathbb E\left[\sum_I\left(W_I-\alpha\cdot\frac{|I|}{P}\right)^2\right]
\le\sum_j\rho_j^2\le P^{-1/4}.
\]
Restricting to $a\ne0$ increases the bound by at most a factor two. For each $a\ne0$ and each $b$, the residues $aj+b$ for which $\|aj/P+\beta(a)\|\le\eps/8$ form a cyclic interval of length at least $\eps P/4-1$. This is more than twice the largest block size, so the interval contains a whole block. Every block has size at least $c_1\eps P$ for an absolute $c_1>0$. By Cauchy--Schwarz the expected largest absolute error in the display is at most $\sqrt{2}P^{-1/8}$. The expected light mass hitting this interval is therefore at least $c_1\eps\alpha-\sqrt{2}P^{-1/8}$. The auxiliary shift $b$ only changes which block we use.

Average over the conditioning and restore the rounding error. Since $P^{-1/8}\le\eps^4$ and $n=O(L)$, the resulting hit probability at half-width $\eps/4$ is $\gg\eps/n$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:spacing}]
Use the representatives above with $a$ least such that $P^{a-1}(P-1)\ge8(BD)^2$. Call this set $\Phi$ and its common denominator $D_0$. Then $a\log P=O(L^4)$ and $\log D_0=O(L^8)$. Fix $H_0=10D_0^2$. Given $R$, let $T$ be least such that $|\varpi|^T>R$ and put $\gamma=\varpi^T$.

For a given point $z$, round each $\phi z$ with $\phi\in\Phi$ to a Gaussian integer. Group these points by the residue of the rounded value modulo $BD$ and by the quadrant of the rounding error in the unit square centred at zero. There are at most $4(BD)^2$ groups. Pair points within each group, leaving at most one unpaired in each. At least half the points belong to pairs. Each pair gives
\[
(\phi-\phi')z=A+w,\qquad A\in BD\Z[i],\qquad |w|\le1.
\]

If $\gamma\mid A$ for any pair, including the case $A=0$, write $\phi-\phi'=c/D_0$ with $0<|c|\le2D_0$. Then $q=D_0A/c$ satisfies $|z-q|\le D_0$ and $|c|^2q=D_0\bar c A\in\gamma\Z[i]$, as required.

If $z$ lacks the approximation, the exponent of $\varpi$ in each $A$ is less than $T$. Choose $\phi,t,s$ independently and uniformly from $\Phi$, $\{0,\ldots,T-1\}$ and $\{1,\ldots,n\}$ respectively, independently of $\mu,\nu$. Then $\nu\theta^{s+t}\mu\phi$ hits $z$ at half-width $\eps/4$ with probability $\gg\eps/(nT)$. Indeed, a paired point is chosen with probability at least $1/2$. Given its pair, either endpoint is equally likely and $t$ is correct with probability $1/T$. Apply Lemma~\ref{lem:pair}.

The common denominator $J=BDD_0P^{n+T}$ makes the hit sets periodic under $J\Z[i]$. Reduce the points lacking the approximation to a period square and choose one representative per occupied cell of diameter at most $\eps/2$. There are $O((J/\eps)^2)$ cells. As in the introduction,
\[
O\left(\frac{nT}{\eps}\cdot\log(J/\eps)\right)=(1/\eps)\cdot L^{O(1)}
\]
draws suffice to hit all representatives at half-width $\eps/4$, since $T$ and $\log J$ are polynomially bounded. By periodicity these rotations hit every point lacking the approximation at half-width $\eps$.
\end{proof}

\section{A probability estimate on finite circles}\label{sec:circles}

We turn to Lemma~\ref{lem:cover}. Recall the prime $\ell$, the integer $d$ and the numbers $x_k$ from Section~2. Put
\[
\xi=\zeta+\zeta^{-1},\qquad K=\Q(i,\xi),\qquad R=\Z[i][\xi].
\]
The real field $\Q(\xi)$ has degree $d$, since $\zeta$ has degree $\ell-1$ and is quadratic over $\Q(\xi)$. Adjoining $i$ doubles the degree over $\Q$, so $[K:\Q(i)]=d$. The elements $x_0,\ldots,x_{d-1}$ form a basis of $R$ over $\Z[i]$. Indeed, for $k\ge1$ the number $\zeta^k+\zeta^{-k}$ is a monic integral polynomial in $\xi$ of degree $k$, by the recurrence for these sums.

To see why finite circles occur, write $x_kz=q_k+e_k$ as in Lemma~\ref{lem:cover}. For a rotation $g=\sum_k c_k x_k$ in $K$ with $c_k\in\Q(i)$ we have
\[
gz=\sum_k c_k q_k+\sum_k c_k e_k.
\]
The first sum belongs to $\Q(i)$. Once we clear denominators, its real part modulo one will depend only on the residue of $g$ at a suitable modulus. We study this term first.

Every nonzero $b\in R$ gives a rotation $b/\bar b$. For a fixed modulus $m$, the reductions obtained by taking $b$ invertible modulo $m$ form the group
\[
G_m=\{b/\bar b:b\in(R/mR)^\times\}.
\]
Take $G_1$ to be trivial. The group is useful because a uniform unit gives a uniform element of $G_m$, the fibres of a homomorphism all having the same size.

Say a probability measure $\mu$ dominates $c$ times another measure $\nu$ if $\mu(A)\ge c\nu(A)$ for every measurable set $A$. We call the distribution of $X-X'$ for independent identically distributed $X,X'$ a \emph{difference distribution}.

\begin{lemma}\label{lem:local}
Let $\Lambda:R\to\Z/m\Z$ be an onto additive map, viewed also as a map on $R/mR$. Suppose every prime $p\mid m$ is sufficiently large and exceeds $2\ell$. If $p\mid m$ and $p\equiv\pm1\pmod\ell$, assume also that $\Lambda$ modulo $p$ vanishes on $\Z[i]$. For $g$ uniform on $G_m$, the distribution of $\Lambda(g)$ dominates
\[
\prod_{p\mid m}(1-Cp^{-1/4})
\]
times a difference distribution on $\Z/m\Z$, where $C$ is absolute.
\end{lemma}

\begin{proof}
The Chinese remainder theorem makes the components of $g$ at different prime powers independent. Independent differences can be combined into a single difference by grouping the first copies and the second copies separately. It therefore suffices to prove the assertion modulo $p^a$ for $p^a\parallel m$.

\emph{The circles modulo $p$.} The roots of the minimal polynomial of $\xi$ are $t+t^{-1}$ for primitive $\ell$-th roots of unity $t$, with $t$ and $t^{-1}$ counted just once. The same description holds over $\overline{\F}_p$, since $p\ne\ell$ and $t+t^{-1}=u+u^{-1}$ implies $t=u$ or $t=u^{-1}$. Frobenius sends $t$ to $t^p$, so all its orbits on the roots have length
\[
f=\min\{j\ge1:p^j\equiv\pm1\pmod\ell\}.
\]
Consequently $\Z[\xi]/p\Z[\xi]$ is a product of $d/f$ copies of $\F_q$, where $q=p^f$. Since $f\mid d$ and $d$ is coprime to $6$, either $f=1$ or $f\ge5$.

In each component we adjoin a formal $i$ with $i^2=-1$. The ratios $b/\bar b$ run over the circle
\[
S_q=\{x+iy:x,y\in\F_q,\ x^2+y^2=1\}.
\]
Indeed, if $-1$ is a nonsquare the algebra is $\F_{q^2}$, conjugation is the $q$th power map and the ratio map has kernel $\F_q^\times$. Its image has size $q+1$ and consists of all roots of $v^{q+1}=1$. In the split case the algebra is $\F_q\times\F_q$, conjugation swaps the coordinates and the ratios are $(u,u^{-1})$ with $u\ne0$. Thus $|S_q|=q\pm1$, and modulo $p$ we have independent uniform points on these circles. Here the reduction $G_{p^a}\to G_p$ is onto because every lift of a unit modulo $p$ is a unit modulo $p^a$.

\emph{Higher digits.} Write $\Lambda$ modulo $p$ as a sum of $\F_p$-linear forms $\lambda:\F_q^2\to\F_p$, one on each component. Surjectivity ensures that at least one is nonzero. Call a tuple regular if in some component its point $v$ satisfies $\lambda(itv)\ne0$ for some $t\in\F_q$. For a nonzero form at most two points of $S_q$ fail this test. Indeed the $v$ with $\lambda(itv)=0$ for all $t$ form a proper $\F_q$-linear subspace, and a line meets the circle in at most two points.

Given a regular tuple modulo $p$, all higher digits of $\Lambda(g)$ are uniform. To see this, lift $t$ in the chosen component, and zero in the others, to $h\in\Z[\xi]$. For $1\le j<a$, multiplication by
\[
\frac{1+p^jih}{1-p^jih}\equiv 1+2p^jih\pmod{p^{j+1}}
\]
permutes the lifts in $G_{p^a}$ of the given tuple. It preserves $\Lambda(g)$ modulo $p^j$ and adds the nonzero element $2\lambda(itv)$ to its next digit. This proves uniformity at each step, conditional on the earlier digits. A uniform lift of a difference distribution is again a difference distribution. Indeed, lift the two copies independently and uniformly, then subtract. We need only estimate the contribution of regular tuples modulo $p$.

\emph{A Fourier estimate.} For every nontrivial additive character $\chi$ of $\F_q^2$ we claim that
\[
|A(\chi)|\ll q^{-1/4},\qquad A(\chi)=\frac{1}{|S_q|}\cdot\sum_{v\in S_q}\chi(v).
\]
For each nonzero $w$, the equations $v,v-w\in S_q$ imply a nontrivial linear equation on $v$ by subtraction. A line meets $S_q$ at most twice, since this conic is nonsingular and contains no line. Thus each nonzero difference occurs at most twice, and the zero difference occurs $|S_q|$ times. By character orthogonality,
\[
\sum_\chi |A(\chi)|^4=\frac{q^2}{|S_q|^4}\cdot\#\{v_1-v_2=v_3-v_4:v_j\in S_q\}=O(1).
\]
Multiplying the argument of $\chi$ by any $u\in S_q$ leaves $A(\chi)$ unchanged. For nontrivial $\chi$ this gives $|S_q|$ distinct characters, since $u-1$ is invertible for $u\ne1$ on the circle. Indeed $(u-1)(\bar u-1)=2-u-\bar u$ can vanish only at $u=1$. This proves the claim.

\emph{The distribution modulo $p$.} If $f\ge5$, choose a component with nonzero form $\lambda$. For $s\in\F_p^\times$ the character $v\mapsto e^{2\pi i s\lambda(v)/p}$ is nontrivial. Fourier inversion on $\F_p$ therefore gives each residue probability $1/p+O(q^{-1/4})$, even after fixing all the other components. Removing the at most two exceptional points in this component costs $O(1/q)$. Since $q\ge p^5$, the remaining measure dominates $1-O(p^{-1/4})$ times the uniform distribution, which is itself a difference distribution.

Suppose $f=1$, or equivalently $p\equiv\pm1\pmod\ell$. The copy of $\Z[i]$ reduces to the diagonal in the product of the components. By hypothesis the component forms sum to zero, so at least two are nonzero. If there are exactly two, they are opposite. Keep the points passing the regularity test in both components. This costs $O(1/p)$ in probability, and the two allowed sets of points are identical. The conditional output is exactly the difference of two independent copies of the same projection.

If there are at least three nonzero forms, let $\mu_1,\mu_2,\mu_3$ be the corresponding projection distributions on $\F_p$. Each point has mass at most $2/(p-1)$ by the line intersection bound. Writing $\widehat\mu_j(r)=\sum_x\mu_j(x)e^{2\pi irx/p}$, Parseval gives $\sum_r|\widehat\mu_j(r)|^2=p\sum_x\mu_j(x)^2=O(1)$. The claim bounds $|\widehat\mu_3(r)|$ by $O(p^{-1/4})$ when $r\ne0$. By Cauchy--Schwarz,
\[
\sum_{r\ne0}|\widehat\mu_1(r)\widehat\mu_2(r)\widehat\mu_3(r)|\ll p^{-1/4}.
\]
Fourier inversion gives probability $1/p+O(p^{-5/4})$ at each residue. Adding the other independent components preserves this estimate. The probability of failing the regularity test in both of the first two components is $O(p^{-2})$. Discarding those tuples still leaves at least $(1-O(p^{-1/4}))/p$ at each residue. This proves the lemma.
\end{proof}

\section{Sampling the remaining rotations}\label{sec:sample}

Let $\sigma_1,\ldots,\sigma_d$ be the embeddings of $K$ into $\C$ fixing $i$, with $\sigma_1$ the given inclusion. For $g=b/\bar b$ with $0\ne b\in R$, each $\sigma_j(g)$ lies on the unit circle, since $\sigma_j(\xi)$ is real. Put $V=(\sigma_j(x_k))_{1\le j\le d,\,0\le k<d}$. This matrix evaluates a polynomial basis at distinct conjugates of $\xi$, so it is invertible. Thus any linear combination of the coefficients $c_k$ of $g$ can also be written as a linear combination of the $\sigma_j(g)$. We will use this for the error sum $\sum_k c_k e_k$ from Section~\ref{sec:circles}.

\begin{lemma}\label{lem:sample}
Suppose $\ell,\log m_0,\log U$ are polynomially bounded, with $m_0,U\ge2$. There are integers $Y>2\ell$ and $D\ge1$ with $Y,\log D$ polynomially bounded, and a set of $(1/\eps)\cdot L^{O(1)}$ elements $g\in K$ with $g\bar g=1$ and $Dg\in R$, with the following property.

Let $1\le m\le m_0$ be an integer coprime to $D$, with all prime factors greater than $Y$. For any $\Lambda$ as in Lemma~\ref{lem:local} and any complex $a_1,\ldots,a_d$ of modulus at most $U$, some $g$ in the set satisfies
\[
\left\|\frac{\Lambda(g\bmod m)}{m}+\re\sum_{j=1}^d a_j\sigma_j(g)\right\|\le\eps.
\]
Here $g\bmod m=D^{-1}(Dg)\bmod m$, and the first summand is viewed modulo one.
\end{lemma}

\begin{proof}
Take $Y>2\ell$ sufficiently large for Lemma~\ref{lem:local} and such that $C Y^{-1/4}\log_2 m_0\le1/2$. This requires only a polynomially bounded $Y$.

\emph{The ideal experiment.} First take $u$ uniform on $G_m$ and $Z_1,\ldots,Z_d$ independent uniform points on the unit circle, independent of $u$. We claim that
\[
\mathbb P\left(\left\|\frac{\Lambda(u)}{m}+\re\sum_{j=1}^d a_j Z_j\right\|\le\eps/4\right)\gg\eps.
\]
By Lemma~\ref{lem:local}, the first term dominates half a difference distribution on $\T$, since $m$ has at most $\log_2 m_0$ prime divisors. This also holds for $m=1$, when the term is zero.

Multiplying all $Z_j$ by an additional common uniform rotation preserves their joint distribution. Conditional on the original $Z_j$, the real part after this rotation has the distribution of $r\cos t$ with $r=|\sum_j a_j Z_j|$ and $t$ uniform on $[0,2\pi]$. Apply Lemma~\ref{lem:diff} to the difference distribution in the first term. This proves the claim for every $r$.

\emph{How many tests are needed?} For each $a_j$ take an $\eps/(4d)$-net of the disk of radius $U$, with its points inside the disk. There are at most $m^{2d}$ choices for $\Lambda$, since its values on a $\Z$-basis of $R$ determine it. The total number $N$ of tests $(m,\Lambda,(a_j))$ on these nets, before imposing coprimality with $D$, satisfies
\[
N\le m_0^{2d+1}(1+16dU/\eps)^{2d}.
\]
Here we count only moduli whose prime factors exceed $Y$. In particular $\log N$ is polynomially bounded.

\emph{Many choices with one denominator.} We want to sample from many rotations while keeping their common denominator small. Take $s$ independent uniform elements of the group $G_m\times(S^1)^d$, where $S^1=\{z\in\C:|z|=1\}$. The $2^s-1$ products over nonempty subsets are uniform and pairwise independent. Indeed, for two distinct subsets there is an index in one and not the other. Conditioning on all other factors leaves the product using this index uniform, while the other product is fixed.

For any one test let $W$ count the subset products that hit at half-width $\eps/4$ in the ideal experiment. Then $\mathbb E\left[W\right]\gg 2^s\eps$ and $\operatorname{Var}(W)\le\mathbb E\left[W\right]$. By Chebyshev's inequality, for an absolute $c_2>0$ sufficiently small,
\[
\mathbb P(W<c_2\eps(2^s-1))\ll\frac{1}{2^s\eps}.
\]
Choose $s=O(\log(2N/\eps))$ large enough to make this less than $1/(4N)$.

\emph{Realising the products in $K$.} We now choose a single list of $s$ factors that works for many moduli at once. Put
\[
B=\lceil10sdm_0\rceil,\qquad T=\frac{10^4}{\eps}\cdot sd^2UB.
\]
To make one factor, take independent uniform $Z_j\in S^1$. Round each entry of $V^{-1}(TZ)$ to the nearest Gaussian integer, then add to its real and imaginary parts independent uniform integers from $\{0,\ldots,B-1\}$. Use the resulting entries as coefficients of $b\in R$ in the basis $(x_k)$. Since $|\sigma_j(x_k)|\le2$,
\[
|\sigma_j(b)-TZ_j|\le6dB,\qquad
\left|\sigma_j(b/\bar b)-Z_j^2\right|\le\frac{12dB}{T-6dB}\le\frac{\eps}{16sdU}.
\]
In particular $b\ne0$, and the $Z_j^2$ are independent uniform points on the circle.

Make $s$ independent choices $b_1,\ldots,b_s$ in this way. For a nonempty subset $I$ put
\[
g_I=\prod_{t\in I}\frac{b_t}{\bar b_t},\qquad D=\prod_{t=1}^s|N_{K/\Q}(b_t)|.
\]
The field norm of $\bar b_t$ equals that of $b_t$ and is the determinant of multiplication by $\bar b_t$ on a $\Z$-basis of $R$. The adjugate formula therefore gives $Dg_I\in R$ for every $I$. Also $D\le(2T)^{2ds}$ since every conjugate has modulus at most $2T$. Thus $\log D$ is polynomially bounded.

Fix one of the $N$ tests. We only need it when $(m,D)=1$, or equivalently when all $b_t$ are units modulo $m$, by the determinant criterion. Conditional on the original phases, each real or imaginary part of a coefficient is uniform on $B$ consecutive integers. Any specified residue modulo $m$ therefore has probability at most $1/m+1/B$. Consequently the probability of any particular list of $s$ residues in $R/mR$ is at most
\[
\left(1+\frac{m}{B}\right)^{2ds}\cdot\frac{1}{m^{2ds}}\le\frac{2}{m^{2ds}}.
\]
On lists of units this is at most twice the probability of the same list under independent uniform sampling from the units. This is a bound on the probability of the list itself, without conditioning on coprimality. It holds for every choice of the original phases. Under uniform sampling of units the ratios are uniform on $G_m$ and independent of the phases.

For any subset, replacing the products of squared phases by the actual $\sigma_j(g_I)$ changes the real sum by at most $\eps/16$, by telescoping the products. It follows that the probability that $(m,D)=1$ and fewer than a fraction $c_2\eps$ of the $g_I$ hit this test at half-width $\eps/2$ is less than $2/(4N)$. Indeed, on lists of units such a failure implies the failure just estimated in the ideal experiment, and the comparison costs at most a factor two.

A union bound fixes one list $b_1,\ldots,b_s$ that works for all the tests coprime to its resulting $D$. Now draw $O(\eps^{-1}\cdot\log(2N))$ independent uniform nonempty subsets of this fixed list. A second union bound gives a choice of subset products hitting every required test at half-width $\eps/2$. Moving from the net to arbitrary $a_j$ changes the sum by at most $\eps/4$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cover}]
We now identify the two terms in Lemma~\ref{lem:sample}. The rational approximations give the term modulo $m$, and their errors give the sum over the complex embeddings.

Every entry of $V^{-1}$ has modulus at most $V_0=2^d d!$. Indeed $(\det V)^2$ is a nonzero integer, since $V^{\mathsf T}V$ is the matrix of traces of products of the real basis elements. These traces are integers because the $x_k$ are algebraic integers. Expanding the cofactors gives the bound. Apply Lemma~\ref{lem:sample} with
\[
m_0=H^d,\qquad U=2dHV_0.
\]
Both logarithms are polynomially bounded. Use the rotations $\sigma_1(g)$ supplied by that lemma. Having fixed $D,Y$, set
\[
M_\ell=(D\cdot Y!)^{1+\lceil\log_2 H\rceil}.
\]
Its logarithm is polynomially bounded.

Suppose $z$ has the approximations in Lemma~\ref{lem:cover}. Write $x_kz=q_k+e_k$ with $|e_k|\le H$, and let $m$ be the least positive integer such that $mq_k\in\Z[i]$ for every $k$. The product of the $b_k$ clears all denominators, so $m\le H^d$.

The choice of $M_\ell$ has two consequences. In $q_k=(M_\ell/b_k)\cdot a_k$, the part of $b_k$ supported on primes dividing $D\cdot Y!$ divides $(D\cdot Y!)^{\lceil\log_2 H\rceil}$. Cancelling this part leaves a numerator divisible by $D$ and a denominator coprime to $D\cdot Y!$. Hence
\[
(m,D\cdot Y!)=1,\qquad mq_k\in D\Z[i]\quad(0\le k<d).
\]

Define an additive map on $R$ by
\[
\Lambda\left(\sum_k u_k x_k\right)=\re\sum_k u_k(mq_k)\pmod m,\qquad u_k\in\Z[i].
\]
If this map were not onto, some prime $p\mid m$ would divide all its values. Evaluating at $x_k$ and $ix_k$ shows that $p$ would then divide both coordinates of every $mq_k$, contrary to the minimality of $m$. If $p\mid m$ and $p\equiv\pm1\pmod\ell$, the assumption on $b_0$ gives $p\nmid b_0$. Thus $mq_0$ is divisible by $p$ in $\Z[i]$, so $\Lambda$ modulo $p$ vanishes on $\Z[i]$ as required.

Write any sampled $g$ as $\sum_k c_k x_k$. Since $Dc_k\in\Z[i]$ and $mq_k\in D\Z[i]$, the number $m\re\sum_k c_kq_k$ is an integer. Its product with $D$ is congruent to $\Lambda(Dg)$ modulo $m$. Inverting $D$ modulo $m$ gives
\[
\re\sum_k c_k q_k\equiv\frac{\Lambda(g\bmod m)}{m}\pmod1.
\]

For the errors, put $(a'_1,\ldots,a'_d)=(e_0,\ldots,e_{d-1})V^{-1}$. Each $|a'_j|$ is at most $dHV_0\le U$. Multiplication by $V$ takes the column of coefficients $c_k$ to the column of images $\sigma_j(g)$, so
\[
\sum_k c_k e_k=\sum_{j=1}^d a'_j\sigma_j(g).
\]
Thus $\re(gz)$ modulo one is exactly the expression in Lemma~\ref{lem:sample} with coefficients $a'_j$. Some sampled rotation therefore hits $z$, proving Lemma~\ref{lem:cover} and Theorem~\ref{thm:main}.
\end{proof}

\end{document}